\documentclass[12pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=23mm,headheight=15pt,headsep=9mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,xcolor,microtype,fancyhdr}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,pdftitle={Sharp Cheeger distortion with a lower bound on prime divisors},pdfauthor={Tuomas Peronvuo}]{hyperref}
\definecolor{ink}{HTML}{142E43}
\definecolor{sea}{HTML}{006856}
\definecolor{muted}{HTML}{465E70}
\definecolor{pale}{HTML}{ECF5F2}
\newcommand{\heading}[1]{\par{\sffamily\bfseries\fontsize{22}{25}\selectfont\color{ink}#1\par}\vspace{2pt}}
\newcommand{\topic}[1]{\par\vspace{4pt}{\sffamily\bfseries\large\color{sea}#1\par}\nobreak}
\newcommand{\flag}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\par\endgroup\smallskip}
\newcommand{\E}{\mathbb E}

\begin{document}

\newcommand{\av}{\mathop{\rm av}}
\newcommand{\Fair}{\mathrm{fair}}
\newcommand{\err}{\mathcal E}
\newcommand{\diam}{\mathcal P}

\newcommand{\F}{\mathsf F}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calE}{\mathcal E}
\newcommand{\calB}{\mathcal B}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Rho}{\mathcal R}
\newcommand{\dlt}{\Delta}
\newcommand{\captn}[1]{{\sffamily\small\color{muted}#1\par}}
\newcommand{\expt}{\mathbb E}
\heading{Sharp Cheeger distortion with a lower bound on prime divisors}
\captn{Tuomas Peronvuo \quad / \quad Finite nilpotent groups with arbitrary generating laws}
\medskip
Let $p$ be any fixed prime, $q=p-1$, $\theta=p^{1/q}$. Range over all
nontrivial finite nilpotent groups $G$ of class at most $L$ whose orders
have no prime divisor below $p$. Give $G$ any generating probability law
$\mu$, with its pushforward to $A=G/G'$, retaining weights and loops.
Write $h_G,h_A$ for conductances and $\lambda_G,\lambda_A$ for the
spectral gaps of the symmetrized walks. Define
\[
 R_L^{\ge p}=\sup_{G,\mu} h_A/h_G,\qquad
 S_L^{\ge p}=\sup_{G,\mu}\lambda_A/\lambda_G .
\]
\flag{\textbf{Theorem.} There are positive constants depending only on
$p$ such that for every $L\ge1$,
\[
  c_p\theta^L\le R_L^{\ge p}\le C_p\theta^L,\qquad
  c_p\theta^{2L}\le S_L^{\ge p}\le C_p\theta^{2L}.
\]
The same bounds hold when restricting to metabelian $p$-groups.}

This establishes the sharp order of growth with no class-dependent
polynomial loss. In particular the sharp orders for odd-order
groups are $3^{L/2}$ and $3^L$. If both 2 and 3 are excluded, they are
$5^{L/4}$ and $5^{L/2}$. The constants need not be uniform in $p$.

\topic{The cost outside the metabelian quotient}
Write $M=G/G''$ and $P_M$ for averaging on its fibers. A second
sharp comparison, proved on pages 15--26, is
\[
  \sup_{G,\mu}\ \sup_{0\ne f:\,P_M f=0}
             \frac{h_A\|f\|_2^2}{E_G(f)}\asymp_p\theta^L
                       \qquad(L\to\infty),
\]
where $E_G$ is the Dirichlet form. The lower bound is realized by a
Heisenberg group with a cyclic action. This separates the two orders
that occur in the spectral proof.

\topic{Where the polynomial losses went}
On the metabelian quotient we group characters by a power of $p$
and an ideal of difference operators. A cyclotomic factor vanishes at
the maximizers of a Vandermonde determinant, giving a strict saving at
each use of the ideal. A separate estimate for conjugation by $p$th
powers handles components at larger primes.

Outside this quotient we select the orders of the differences before
shortening the generators. The unused lower central depth pays for the
remaining conjugators. Powering both inputs of an alternating pairing
keeps the longest list from charging its length a second time.

\captn{Self-contained proof establishing sharp prime-dependent conductance,
spectral-gap and non-metabelian bounds for all finite nilpotent groups,
extending \href{https://hexagonmath.org/pdf/2612.06153v1}{Hexagon 2612.06153v1}.
Accompanied by an exact finite verification suite and a Lean~4 formalization
blueprint in the companion repository.}
\newpage
\heading{Walks, projections and generators}
Write $[x,y]=xyx^{-1}y^{-1}$ and $R_g f(x)=f(xg)$, using uniform
probability on each finite group. Set
\[
 b_G(f)=\tfrac12\E_\mu\|R_g f-f\|_1,\qquad
 E_G(f)=\tfrac12\E_\mu\|R_g f-f\|_2^2 .
\]
Conductance is the minimum of $b_G(1_B)/\pi(B)$ over $0<\pi(B)\le1/2$.
The gap is the minimum of $E_G(f)/\operatorname{Var}(f)$ over nonconstant
functions. Both forms are unchanged by symmetrizing $\mu$, which we do.
The forms agree on indicators and $\lambda_G\le2h_G$ by a minimizing cut.

For a quotient $Q$ let $P_Q$ be averaging on its fibers. If
$\|f-P_Qf\|_2^2\le D b_G(f)$ on indicators then
\[
                       h_G^{-1}\le h_Q^{-1}+2D. \tag{1}
\]
Indeed $b_Q(P_Q f)\le b_G(f)$ by contraction. Integrating the cut inequality
over level sets above and below a median gives
$b_Q(u)\ge h_Q\inf_t\|u-t\|_1$ for real $u$.
For $f=1_B$ with $\pi(B)\le1/2$ the latter infimum for $f$ is $\pi(B)$,
and $\|f-P_Qf\|_1=2\|f-P_Qf\|_2^2$ by conditioning. Use the triangle inequality.

For any nontrivial character $\xi$ on $A$ let $\|t_g\|_{\mathbb T}$ be
the distance of its phase in turns to the nearest integer. The preimage
of $\lfloor m/2\rfloor$ consecutive residues in its image of order $m$
loses at most $m\|t_g\|_{\mathbb T}$ residues under translation by $g$.
Consequently
\[
              h=h_A\le3\E_\mu\|t_g\|_{\mathbb T}. \tag{2}
\]

\topic{Generators with small displacement}
For a unit vector $v$ of a unitary representation $\rho$ put
$d(g)=\|\rho(g)v-v\|$ and $E=E_\rho(v)=\frac12\E_\mu d(g)^2$.
The support letters with $d(g)\le\delta=2\sqrt{E/h}$ generate $G$.
Indeed the discarded mass is at most $h/2$, and a proper subgroup of
$A$ containing all retained images would contradict its conductance.
If $E=0$ all support letters are retained.

We use the standard lower central series $\gamma_1(G)=G$,
$\gamma_{j+1}(G)=[\gamma_j(G),G]$ and
$[\gamma_i,\gamma_j]\le\gamma_{i+j}$, the latter by induction using
the three-subgroup lemma. The commutator product identities give
multilinearity of a length-$j$ simple commutator modulo $\gamma_{j+1}$
on $G/\gamma_2$, and these commutators generate $\gamma_j/\gamma_{j+1}$.
Descending through the layers proves that lifts generating $A$ generate $G$.

\newpage
\heading{Detection by two walks}
Let $X,Y$ be independent products of $m=\lceil1/h\rceil$ independent
increments of law $(\delta_1+\mu)/2$. Use the same letters for their
projections. We record two estimates used throughout the proof.
For a nontrivial alternating bicharacter $B$ of $A$,
\[
              \E|1-B(X,Y)|\ge c_0>0 . \tag{3}
\]
The constant is absolute. Here is a proof of the two-walk estimate
from \href{https://hexagonmath.org/pdf/2612.06153v1}{Hexagon 2612.06153v1}.

Let $D$ be its radical, $b=\mu(A\setminus D)\ge h$ by the subgroup cut,
and $r=\lceil\sqrt{b/h}\rceil$. For $s\notin D$ let $t(g)$ be the
centered phase of $B(s,g)$ in turns and put
$J=\E_\mu\min(1,r^2t(g)^2)$. Equation (2) and Cauchy--Schwarz give
\[
          h/3\le\E_\mu|t(g)|\le J/2+\sqrt{bJ}/r\le J/2+\sqrt{hJ}.
\]
Thus $J\ge h/16$. For $|u|\le1/2$ we have
\[
 \tfrac1{32}\min(1,r^2u^2)\le r^{-1}\sum_{a=1}^r\sin^2(\pi au)
            \le\max_{a\le r}\sin^2(\pi au)\le10\min(1,r^2u^2).
\]
For $r=1$ use $|\sin(\pi u)|\ge2|u|$. For $r\ge2$, if $|u|\ge1/r$
use the geometric sum, giving a lower bound $1/2-1/(4r|u|)$.
Otherwise sum $4a^2u^2$ up to $\lfloor r/2\rfloor\ge r/3$.

Hence a fixed positive fraction of the $a$ have
$f_a=\E_\mu\sin^2(\pi a t(g))\ge J/64$.
For each such $a$, $\E B(s,Y)^a=(1-f_a)^m\le e^{-1/1024}$ by symmetry.
Averaging and using the upper trigonometric bound gives
$\E\min(1,r^2t(Y)^2)\gg1$. Average this over $s$ sampled from $\mu$
conditioned off $D$. With probability bounded below in $Y$ the conditional
average over $s$ is bounded below. For such $Y$,
$\E_{s\sim\mu}\sin^2(\pi t(Y))\gg b/r^2\gg h$ with $t$ indexed by $s$.
Thus $\E_X B(X,Y)$ lies in $[0,1]$ and is bounded away from one on this
event. This proves (3).

\topic{The cost of using these walks}
With $Z=[X,Y]$ and $f$ an indicator,
\[
 \E d(X)^2\le mE,\qquad \E\|R_Z f-f\|_1\le 4m b_G(f). \tag{4}
\]
For the first bound the lazy expectation $P=\E_{\rm inc}\rho(g)$ has
spectrum in $[0,1]$. Use $I-P^m\le m(I-P)$ in the squared displacement.
The second follows by telescoping the word and using symmetry.
\newpage
\heading{Examples and a phase inequality}
First consider the metabelian case. Let $K=G'$ be abelian and
$h=h_A$. We write $K$ additively. Conjugation on $K$ factors through
$A$ and acts by commuting automorphisms.

\topic{The lower bound}
The lower bound is realized by a cyclotomic semidirect product.
Let $\zeta_p$ be a primitive $p$th root of unity. At $L=tq$,
use the additive group of $\mathbb Z[\zeta_p]/(1-\zeta_p)^L$ acted on by
a cyclic group of order $p$ via multiplication by $\zeta_p$. Translation by
one and this action, with their inverses, give a fixed projected walk on
$C_p^2$. The lower central terms from the second onward are successive
powers of $1-\zeta_p$ on the additive group, so the class is $L$. Since $\prod_{i=1}^{p-1}(1-\zeta_p^i)=p$ and each factor is an
associate of $1-\zeta_p$ by the geometric series in both directions,
$(1-\zeta_p)^q$ generates $(p)$. Thus each coordinate in the integral power basis
runs modulo $p^t$. Each move changes the first coordinate by at most one,
since $1+\zeta_p+\cdots+\zeta_p^{p-1}=0$.
A half interval in that coordinate has conductance $O_p(p^{-t})$.
Round $L$ down to a multiple of $q$, using an abelian example for $L<q$.

\topic{A short string on an abelian module}
Set $R=R_p\ge q$ a sufficiently large integer depending only on $p$,
$\epsilon=2^{-2R-2}$ and $\Psi(e^{2\pi i t})=\min(1,\|t\|_{\mathbb T}/\epsilon)$.
Let $g$ act by an automorphism on an additive abelian group $N$,
$x=1-g$, and let $\lambda$ be a character. For $1\le r\le R$ and $z\in N$
suppose $\lambda$ kills $x^{r+1}\mathbb Z[g]z$. Then
\[
 \Psi(\lambda(x^rz))\le\frac{1}{r+1}\sum_{i,j=0}^r\Psi(\lambda(g^{i+2j}z)). \tag{M1}
\]
Indeed $g^n(1-g^m)^r\equiv m^r x^r\bmod x^{r+1}$ in $\mathbb Z[g]$.
For centered phase $a$ of $\lambda(x^rz)$ in turns, the signed binomial sum
of the phases at $n,n+m,\ldots,n+rm$ equals $m^ra$ modulo one.
If $|a|\ge2^r\epsilon$, take $m=1$. At least one phase has norm at least
$\epsilon$. Otherwise take $m=2$, when $2^r|a|\le1/4$ and some phase has
norm at least $|a|$. Sum the $r+1$ capped phases. For $m=1$ average over starts
$n=2j$ and for $m=2$ over starts $n=i$, $0\le i,j\le r$. The same
right side results. 
The mass is $r+1$, independent of the character and input.

\newpage
\heading{Choosing and compressing directions}
The action of $A$ on $K$ by conjugation is well-defined and commutative.
For the augmentation ideal $I\subseteq\mathbb Z[A]$ generated by the
differences $1-g$, $I^jK=\gamma_{j+2}(G)$,
so $I^{L-1}K=0$. Fix any symmetric generating set $S$ of $A$. Starting at
a nontrivial character $\chi$ of $K$, let $\lambda$ denote the current
character. Take the largest $r\ge1$ for which $\lambda$ is nontrivial on
$(1-g)^rK$ for some word $g$ of length at most $q$ in $S$. If there is
no such $r$, $\lambda$ is invariant and we stop. For a maximizing $g$ put
$x=1-g$. Then $\lambda$ annihilates $x^{r+1}K$.

\topic{Why there is at most one string shorter than $q$}
Suppose $d=r+1\le q$. For $s_1,\ldots,s_d\in S$, with repetitions allowed,
multilinear polarization gives
\[
 \sum_{J\subseteq[d]}(-1)^{d-|J|}
       \left(1-\prod_{j\in J}s_j\right)^d
       \equiv d!\prod_{j=1}^d(1-s_j)\pmod{I^{d+1}}.
\]
Replace the inner difference by $\sum_{j\in J}(1-s_j)$ modulo $I^2$.
Only monomials using every index survive the alternating sum.
Let $J_d$ be the ideal generated by the powers on the left as the letters
vary. Then $\lambda$ kills $J_dK$, since each ring multiplier can be absorbed
into the input to a power. The generator differences generate $I$, and
$d!$ is invertible on $K$. Thus $I^dK\subseteq J_dK+I^{d+1}K$.
Iterating by multiplication by $I$ gives $I^dK\subseteq J_dK$ by nilpotence.
Consequently $\lambda\circ x^r$ is invariant.

\topic{Two ways to take the step}
For $r\le R$ take $Q(u)=(1-u)^r$, set
$\lambda_{\rm next}=\lambda\circ Q(g)$ and use (M1).
For $r\ge q$, $r+1\le\theta^r$ since $\log(1+t)/t$ decreases.
A possible terminal exception costs $O_p(1)$.

For $r>R$, put $D=pq/2$, $r-R=mD+s$ with $0\le s<D$, and
\[
 P_p(u)=\prod_{j=1}^{p-1}(1-u^j)^{p-j},\qquad
 A_r(u)=(1-u)^sP_p(u)^m,\qquad Q(u)=A_r(u)(1-u)^R.
\]
Use the same update $\lambda_{\rm next}=\lambda\circ Q(g)$.
Modulo $x^{r+1}$, $Q(g)$ equals $x^r\prod_{j=1}^{p-1}j^{m(p-j)}$.
This multiplier is invertible on $K$, so the new character is nontrivial.
On $|u|=1$, $|P_p(u)|$ is the modulus of the Vandermonde determinant
on $1,u,\ldots,u^{p-1}$. Hadamard gives $|P_p(u)|\le p^{p/2}=\theta^D$.
By Parseval and $\deg A_r=O_p(r)$,
\[
                 \|A_r\|_1\le C'_p\sqrt{1+r}\,\theta^{r-R},
\]
where the norm is the sum of absolute coefficients.

\newpage
\heading{A uniform coefficient bound}
One can remove the factor $\sqrt{1+r}$ from the preceding estimate.
Write $d=\deg P_p$ and
$f(t)=e^{-idt/2}P_p(e^{it})/\theta^D$. Up to a constant phase $f$
is a real product of sines. Its absolute value reaches one exactly
at primitive $p$th roots, since equality in Hadamard requires orthogonal
rows. Near these finitely many points $(\log|f|)''<0$, by differentiating
the sine factors. Thus for $x$ the distance to this set we have
$|f|\le e^{-c_p x^2}$ and $|f'|\le C_p x$ locally, and with adjusted
constants on the whole period.

For $m\ge1$ this gives
$\|f^m\|_2^2\ll_p m^{-1/2}$ and $\|(f^m)'\|_2^2\ll_p m^{1/2}$
by Gaussian integration, treating $m=1$ separately for the derivative.
If $a_j$ are the coefficients of $P_p^m/\theta^{mD}$, Parseval gives
\[
  \sum_j \left(1+\frac{(j-md/2)^2}{m}\right)|a_j|^2
                      \ll_p m^{-1/2}.
\]
The shifted frequencies remain orthogonal. Since the inverse weights
sum to $O(\sqrt m)$, Cauchy--Schwarz gives $\sum_j|a_j|\ll_p1$.
As $s<D$ depends on $r$ but is bounded in terms of $p$,
$\|A_r\|_1\le C'_p\theta^{r-R}$, also for $m=0$.

\topic{A long string}
For $R<r\le L$ let $Q_b(u)=A_r(u)(1-u^b)^R$ for $b=1,2$,
so $Q_1=Q$. Let $J$ be the union of their supports. Taking the
fixed threshold $R_p$ sufficiently large ensures
\[
 |J|\le\theta^r/16,\qquad \|A_r\|_1\le\theta^r/16.
\]
Indeed $|J|=O_p(1+r)$ uniformly in $R\le r$, and $\theta>1$.
For the same module variables as in (M1) suppose
$\lambda$ kills $x^{r+1}\mathbb Z[g]z$. Then
\[
 \Psi(\lambda(Q(g)z))\le\sum_{j\in J}
  \left(1+2^{-R}\sum_{b=1}^2|[u^j]Q_b|\right)\Psi(\lambda(g^jz)).
 \tag{M2}
\]
The total cost is at most $|J|+2\|A_r\|_1\le\theta^r/4$.

\topic{Why the two dilations suffice}
If one input on the right has phase distance at least $\epsilon$ we
are done. Otherwise all their phase distances equal $\epsilon$ times
their capped values. Let $a$ be a centered phase of the target.
The output phase for $Q_b$ is $b^R a$ modulo one by the congruence
$Q_b\equiv b^R Q_1\bmod(1-u)^{r+1}$. If $|a|\ge2^R\epsilon$,
use $b=1$. Otherwise use $b=2$, when $2^R|a|\le1/4$. In both cases
the output phase distance is at least $2^R\epsilon\Psi(e^{2\pi i a})$.
Subadditivity of phase distance, followed by division by $2^R\epsilon$,
proves (M2). Again the displayed weights are independent of the
choice of dilation made in the proof.

\topic{Consequences for a whole list}
If $t$ is the sum of all the chosen orders, the total mass of the
iterated inequalities is at most $C'_p\theta^t$, allowing for the
single possible terminal exception. All choices of powers in a string
of order $r$ have exponent $O_p(r)$, including those in (M1).
Thus the resulting conjugators have length $O_p(t)$ in the chosen
generators. Use a common $R,\epsilon$ for $p$ and the next prime $p_+$ by making $R$ large enough for both. In applying the rule at $p_+$ to a character on the higher-prime part of $K$, the resulting rate is $\theta_+=p_+^{1/(p_+-1)}<\theta$.
\newpage
\heading{An ideal with a strict saving}
Assume $K\ne0$, $L\ge2$. Work in the image of $\mathbb Z[A]$ acting on
$K$, or on its $p$-primary part $K_p$ and prime-to-$p$ part $K_+$ separately.
A polynomial in differences with invertible constant term is a unit
because $I$ acts nilpotently. Write $x_g=1-g$ and
$\Phi_p(u)=1+u+\cdots+u^{p-1}$.

\topic{A polynomial of bounded degree for each fixed prime}
For a large fixed multiple $d=mD$ of $D=pq/2$, put
\[
  J_g=P_p(g)^m\Phi_p(g),\qquad
  \|P_p^m\Phi_p\|_1\le\tfrac12\theta^d,\qquad
  \tfrac12\theta^d\ge2 .\tag{M3}
\]
To see the choice is possible, $\Phi_p$ vanishes at every maximizing
point for $|P_p|$. The Gaussian bound above gives
$\int |P_p(e^{it})^m\Phi_p(e^{it})/\theta^d|^2\,dt\ll_p m^{-3/2}$
over a period, by the extra squared distance to these points.
Parseval and Cauchy--Schwarz over $O_p(m)$ coefficients give a ratio
$O_p(m^{-1/4})$. We take $d\ge2$.

Let $J,W$ be the ideals generated by $J_g,x_g^d$ respectively, with
$g$ ranging over words of length at most $d$ in $S$. We have
$J\subseteq I^d$. For each such $g$, $J_g$ and $x_g^d\Phi_p(g)$
generate the same ideal, since the geometric sums from $1-g^j$ have
constant terms $j<p$ in the difference variable. Let $H$ be the ideal
generated by $x_{s^p}$ for $s\in S$. With $a=v_p((d!)^{d^2})$ we have
\[
  p^a I^d K_p\subseteq WK_p,\qquad p^a H^d K_p\subseteq JK_p,
       \qquad HK_+=IK_+ .\tag{M4}
\]

\topic{Polarization without division}
Fix any $d$ generator differences, allowing repeats, and let $B$ be the
ideal they generate. Polarizing as above gives $d!B^d\subseteq W+B^{d+1}$.
Multiply successively by powers of $B$ and iterate. Since
$B^{d(d-1)+1}\subseteq W$ by pigeonholing, $(d!)^{d^2}B^d\subseteq W$.
Taking all tuples and removing units on $K_p$ proves the first inclusion.
For $H$ use the same proof with $s^p$ since
$x_{g^p}^d=x_g^d\Phi_p(g)^d\in J$. On $K_+$, $\Phi_p(s)$ is a unit,
giving the equality.

\newpage
\heading{Choosing the power of the character}
Take a nontrivial $K$-character $\chi$. Say a character detects a
submodule if it is nontrivial there. If $\chi$ is trivial on $K_+$,
write its order as $p^e$ and set $t=0$. Otherwise put $e=\infty$ and
take $t$ largest with $\chi$ detecting $I^t K_+$. In either case
$t\le L-2$. Set
\[
 b=\lfloor L/q\rfloor,\quad B=a+3+\lceil d/q\rceil,\quad
 s_i=\max(0,\min(e-1,b)-Bi-t).
\]
Choose $k$ largest with $\chi^{p^{s_k}}$ detecting $J^kK$ and write
$s=s_k$. Index zero is admissible and $kd\le L-2$. All these choices
are unchanged on conjugating $\chi$. In particular $qs+t\le L$.

\flag{If $\chi^{p^s}$ detects $I^rJ^kK$, then
\[
                         qs+kd+r\le L+O_p(1). \tag{M5}
\]
The bound on the right is independent of the order of $A$ and the
number of generators.}

Detection on $K_+$ gives $kd+r\le t$. For $s=0$ use nilpotence.
For $s>0$ and $r<d$ use $qB\ge d$ in the formula for $s$. For
$s\le a$ the possible excess is at most $qa$. It remains to treat
detection on $K_p$ with $r\ge d$ and $n=s-a>0$.

\topic{Trading one power of $p$ at a time}
By (M4), $p^s I^r J^k K_p\subseteq
p^n W I^{r-d}J^k K_p$. Fix one generator $x^d$ of $W$, $x=1-g$.
Write $\Phi_p(g)=pV(x)+(-x)^q$ with $V(0)=1$. By invertibility of $V$
and the description of $J_g$,
\[
   p^n x^d\ \in\ (x^{d+qn})+
       \sum_{i=0}^{n-1}p^{n-1-i} x^{qi} (J_g).\tag{M6}
\]
Here parentheses denote principal ideals. Indeed apply
$p x^d\in (J_g)+(x^{d+q})$ successively to the still unexpanded
term. It is important to keep the very same $x$ throughout.

\newpage
\heading{Removing the error terms}
For $w\ge d+q$ the reverse substitution gives
\[
 x^w\in (x^{w-d-q}J_g)+p(x^{w-q}).
\]
Consequently $x^{qi}$ lies in the sum of the ideals
$(p^u J_g^v x^w)$ over $u,v,w\ge0$ with
$qu+(d+q)v+w=qi$, $w<d+q$. In the sum in (M6) the resulting
power of $p$ has exponent
\[
 n-1-i+u=s-a-1-(1+d/q)v-w/q\ \ge\ s-B(1+v).
\]
It is nonnegative, so it is at least $s_{k+1+v}$. After multiplication
by $I^{r-d}J^k$ all these terms have images killed by $\chi$, by the
maximal choice of $k$. The first term in (M6) has resulting image in
$I^{kd+r+q(s-a)}K_p$. Detection forces $kd+r+q(s-a)\le L-2$,
proving (M5).

\topic{Two ways to obtain an invariant character}
Put $F=p^a2^d$ and fix an integer $D_0>d$ so large that
$\eta=F^{1/D_0}\theta_+/\theta<1$. Begin at $\chi^{p^s}$. We specify
a list of operations, assigning each step a bound for its mass.
Let $M$ be the product of those bounds. In both cases the last
character is nontrivial and invariant under $A$.

\textbf{Case 1.} If $t<D_0(k+1)$, choose $k$ generators $J_g$ whose
product is detected on $K$ by the starting character. Such a product
exists by the definition of $J^k$ since ring multipliers are absorbed
in the input. Precompose with them and finish by the greedy rule at
$p$. If its order is $r$, the starting character detects $I^rJ^k K$.
Use mass $\theta^d/2$ per $J_g$ and the bounds of (M1)--(M2) for
the greedy rule, allowing mass $\theta^j$ for a long step of order $j$.
By (M5),
\[
                 p^s M\ll_p p^s(\theta^d/2)^k\theta^r
                          \ll_p\theta^L 2^{-k}. \tag{M7}
\]
The capped phase is subadditive under multiplication, so (M3) gives
the stated mass even without a vanishing hypothesis on the next power.

\newpage
\heading{Separating the larger primes}
\textbf{Case 2.} Suppose $t\ge D_0(k+1)$. Choose $d(k+1)$ letters
$u_j\in S$ and form $k+1$ operators
\[
      T_i=p^a\prod_{j=id+1}^{(i+1)d}(1-u_j^p),\qquad 0\le i\le k .
\]
By (M4) the product maps $K_p$ into $J^{k+1}K_p$, which
$\chi^{p^s}$ kills since $s\ge s_{k+1}$. On $K_+$ the images of
these products sum to $I^{d(k+1)}K_+$, since $p$ is invertible
there. As $d(k+1)\le t$, choose the letters so the product is
detected there. The character after these steps is trivial on $K_p$
and nontrivial on $K_+$.

Finish with the greedy rule at $p_+$ applied on $K_+$. Its total order
is at most $t$, and its leading multipliers need be invertible only on
$K_+$. Each $T_i$ costs at most $F$ by expansion and subadditivity.
Thus
\[
       p^s M\ll_p p^s F^{k+1}\theta_+^t
                     \le\theta^L\eta^t .\tag{M8}
\]
Here $qs+t\le L$ and $k+1\le t/D_0$. This also covers a group with
no $p$-primary part.

\topic{Why the choices work for an entire orbit}
Every image tested in constructing a list is stable under the action
of $A$. All operators commute with that action. A list chosen from
any one character can therefore be used on its entire orbit.
The last character is fixed by the action and hence the same for
the whole orbit. During the construction two characters may have
the same image. We retain separate indices for them.

\flag{With $\omega_{kt}=2^{-k}$ in Case 1 and $\omega_{kt}=\eta^t$
in Case 2, both cases give $p^sM\ll_p\theta^L\omega_{kt}$. Moreover
\[
     \sum_{k,t\ge0}(1+k+t)^2\omega_{kt}<\infty .
\]
In each case the index controlling the decay bounds the other index
up to a fixed linear factor.}
\newpage
\heading{Moving the projections one step at a time}
Take a nonlinear irreducible representation $\rho$ and a unit vector
$v$. Use the generating letters with displacement at most
$\delta=2\sqrt{E_\rho(v)/h}$ and their images $S$ in $A$.
The $K$-characters occurring in $\rho$ form a single nontrivial orbit,
since orbit sums are invariant and the trivial character would give
a representation of $A$. Denote their projections by $P_\chi$.

Index the lists above by steps $i$, starting at
$\lambda_{0,\chi}=\chi^{p^s}$ and ending at the common invariant
character $\lambda_*$. For $z\in K$ let
\[
  B_i(z;v)^2=\sum_\chi \|P_\chi v\|^2\Psi(\lambda_{i,\chi}(z)).
\]
For a step with assigned mass $m_i$ we claim
\[
             B_i(z;v)\le\sqrt{m_i}\big(B_{i-1}(z;v)+C_p\delta\big).
                                                        \tag{M9}
\]
Indeed the phase bound for that step has weights $c_w$ of sum
at most $m_i$ on conjugations by $w$. For a step of bounded length
each $w$ has displacement $O_p(\delta)$. The relation
$P_\chi\rho(w)=\rho(w)P_{\chi^w}$ with
$\chi^w(z)=\chi(wzw^{-1})$ and equivariance give
\[
 B_{i-1}(wzw^{-1};v)=B_{i-1}(z;\rho(w)^{-1}v)
                       \le B_{i-1}(z;v)+d(w).
\]
The inequality follows from the contraction defining the seminorm.
This proves (M9) for the short steps, including $J_g$ and $T_i$.

\topic{A long step of order $r$}
Use $m_i=\theta^r$ or $\theta_+^r$ as appropriate. The actual sum of
weights is at most $m_i/4$ by (M2). Discard indices $\chi$ for which
$\|P_\chi(\rho(w)-1)v\|>\|P_\chi v\|/2$ for some shift $w$ in this step.
Their squared mass is at most $4\sum_w d(w)^2\ll_p r^3\delta^2$
by orthogonality and the $O_p(r)$ shifts of length $O_p(r)$.
Charge this once on the left since $\Psi\le1$. For the others use
$\|P_\chi v\|^2\le4\|P_{\chi^w}v\|^2$ in each term, then reindex.
This costs at most $m_i B_{i-1}(z;v)^2$. As $r^3\ll_p m_i$, (M9) follows.

\newpage
\heading{From the invariant character to the cut}
Every assigned mass in (M9) is at least two by (M3), taking $R$
large enough. Divide by the square root of the cumulative product
and sum the resulting geometric series. As the last character is the
same on the whole orbit, for every $z\in K$ we obtain
\[
  \Psi(\lambda_*(z))\ll_p M\big(B_0(z;v)^2+\delta^2\big).
\]
Since $\lambda_*$ kills $IK$, its value on $Z=[X,Y]$ comes from a
nontrivial alternating bicharacter on $A$. This follows by passing
to $G/[K,G]$ and using generation by commutators. Apply (3),
$\Psi(\eta)\asymp_p |1-\eta|$, (M7)--(M8), then rescale. Thus
for any nonzero vector, with indices chosen on its unit direction,
\[
 \|v\|^2\ll_p\theta^L\omega_{kt}\left(\frac{E_\rho(v)}h+
       \E_Z\sum_\chi\|P_\chi v\|^2 p^{-s}|1-\chi(Z)^{p^s}|\right).
                                                         \tag{M10}
\]
The walks producing $Z$ are the same in every summand.

\topic{A consequence for the spectral gap}
For unit $v$ the phase term inside the expectation is at most
$d(Z)$ by telescoping the power and Cauchy--Schwarz. By (4) and
$d(Z)\le2d(X)+2d(Y)$, its expectation is $O(\sqrt{E_\rho(v)/h})$.
Thus $h/E_\rho(v)\ll_p\theta^{2L}$. Linear characters factor through
$A$ and $\lambda_A\le2h$, proving the metabelian gap bound.

\topic{Resolving powers on an indicator}
For $|\eta|=1$ and integers $0\le s\le l$,
\[
 p^{-s}|1-\eta^{p^s}|
    \ll_p\sum_{j=s}^{l}p^{-j}|1-\eta^{p^j}|^2+p^{-l} . \tag{M11}
\]
Use the first phase distance in turns at least $1/(2p)$. Before it,
the distance multiplies by $p$ at each step. If it is never reached,
the remainder suffices. When $\eta^{p^{l+1}}=1$ one may omit the
remainder, since a nontrivial final phase then has distance at least
$1/p$ and there has been no wrapping before the threshold.

\newpage
\heading{Disjoint arcs of powers of a prime}
For a fixed $z\in K$ let $f$ be an indicator on $G$,
$D_z=\|R_z f-f\|_1$. Now $P_\chi$ denotes the full projection in
the regular representation. For every $j\ge0$,
\[
 \sum_\chi\|P_\chi f\|_2^2|1-\chi(z)^{p^j}|^2
       =\|R_{z^{p^j}}f-f\|_1\le p^j D_z .\tag{M12}
\]
Indeed the squared difference of indicators is the absolute difference,
and one can telescope. We also need, for each fixed $u\ge1$,
\[
 \sum_{j\ge0}p^{-j}\!\!\sum_{\chi:\,e(\chi)=j+u}
        \|P_\chi f\|_2^2|1-\chi(z)^{p^j}|^2
     \ll_p(1+u)D_z .\tag{M13}
\]
Here $e(\chi)$ is the order exponent defined before (M5).
This is the prime-power analogue of the binary disjoint-arc estimate
in \href{https://hexagonmath.org/pdf/2612.06153v1}{Hexagon 2612.06153v1}.

\topic{A cyclic estimate}
Let $Q_e$ average over the subgroup generated by $z^{p^e}$. It fixes
all the indicated components when $e=j+u$. The inner sum is therefore
at most $\|(R_{z^{p^j}}-1)Q_e f\|_2^2$. On one $z$-orbit of length $N$
let $\Delta$ be the proportion of edges changing the indicator.
The projection averages on residue classes modulo $m=\gcd(N,p^e)$.
If $m\le p^j$ the difference vanishes since $m$ is a power of $p$.

Otherwise the arcs of length $p^j$ starting at sites in one residue
class are disjoint. They contain at most $N\Delta$ changes in total,
so the difference of the two averages has modulus at most
$m\Delta\le p^{j+u}\Delta$. Its average absolute value over sites is
also at most $p^j\Delta$ by contraction. Its mean square is at most
\[
           \min\{1,\ p^j\Delta,\ (p^{j+u}\Delta)^2\}.
\]
Multiply by $p^{-j}$ and sum. Below $p^j\Delta=p^{-2u}$ and above
$p^j\Delta=1$ the sums are geometric and $O_p(\Delta)$. Between
the thresholds at most $2u+2$ terms each cost at most $\Delta$.
For $\Delta=0$ every term vanishes. Averaging over orbits proves (M13).

\newpage
\heading{Summing the metabelian components}
Decompose $f$ orthogonally into irreducible summands for right
translation. Each $P_\chi$ respects that decomposition. Among the
nonlinear summands, group nonzero components by $(k,t)$ chosen
in (M10). Denote their total squared norm by $V_{kt}$. We estimate
the phase terms at fixed $z$ in each group.

\topic{Orders dividing $p^{b+1}$}
Here $t=0$ and $s=(e-1-Bk)_+$, using $x_+=\max(x,0)$.
Take $l=e-1$ in (M11), with no remainder. Every term has
$1\le u=e-j\le Bk+1$. Enlarge the selected masses to the full
character projections and use (M13) for each $u$. This part of
the phase sum is at most $C_p(1+k)^2D_z$.

\topic{All other orders}
Now $s=(b-Bk-t)_+$ is fixed in the group. Take $l=b+H$ in (M11)
for a positive integer $H$ to be fixed. Apply (M12) to each main
term and keep the remainder on the selected components only.
The resulting bound is
\[
           C_p\big((1+Bk+t+H)D_z+p^{-b-H}V_{kt}\big).
\]
Since $\theta^Lp^{-b}\le p$ and $\omega_{kt}\le1$, a fixed sufficiently
large $H=H(p)$ lets us absorb the remainder in (M10) after summation
over this group.

\topic{Conclusion for the metabelian quotient}
The selected energies sum to at most $E_G(f)=b_G(f)$.
By (4), $\E D_Z\le8b_G(f)/h$. Therefore
\[
 V_{kt}\ll_p\theta^L\omega_{kt}(1+k+t)^2 b_G(f)/h .
\]
Summing over $k,t$ gives
$\|f-P_Af\|_2^2\ll_p\theta^L b_G(f)/h$, since linear characters
span the functions on $A$. Applying (1) proves
\[
                    h_A/h_G\ll_p \theta^L
                        \qquad(G''=1). \tag{M14}
\]
The case of an abelian group is immediate.
\newpage
\heading{The metabelian quotient}
\captn{The second comparison applies to arbitrary finite nilpotent groups in the theorem.}
\medskip

We now return to general nilpotent groups. Retain the symmetrized walk,
$h=h_A$ for $A=G/G'$, $q=p-1$, $\theta=p^{1/q}$ and the class bound $L$.
Every prime dividing the order of the finite nilpotent group $G$ is at
least $p$. Set $M=G/G''$ and let $P_M$ average on its fibers.

\flag{\textbf{Theorem.} There is a constant $C_p$ depending only on $p$
such that, for every function $f$,
\[
               \|f-P_M f\|_2^2\le C_p\theta^L\, E_G(f)/h .
                                                        \tag{D1}
\]
In particular $h/h_G\le h/h_M+2C_p\theta^L$ by (1).}

We use the walk estimates (3)--(4) and the two scalar inequalities
(M1)--(M2) from the preceding sections. The proof below gives the
selection and displacement arguments in full.

Take an irreducible unitary representation $\rho$ nontrivial on $G''$
and a unit vector $v$. Work in its faithful image, again called $G$,
using the original $h$, $L$ and projected law. Put
\[
 d_u(g)=\|(\rho(g)-I)u\|,\qquad d=d_v,\quad
 E=\tfrac12\E_\mu d(g)^2,\quad \delta=2\sqrt{E/h}.
\]
The projected support letters of displacement at most $\delta$ give
a symmetric generating set $S_0$, by the subgroup argument preceding
(3). A bicharacter on the new abelianization pulls back along a
surjection from the original one.

\topic{Three sources of length}
We choose difference orders by one lexicographic maximization. This
allows us to shorten conjugators using the unused lower central
depth. For image operators we then estimate spectral projections one
step at a time. Finally we power both inputs of an alternating pairing
to eliminate the cost of the longest remaining conjugator.

\newpage
\heading{The words used in the maximization}
Write $D_0=G$, $D_{j+1}=D_j'$ and take $s$ last with $D_s\ne1$.
Thus $s\ge2$ and $2^s\le L$ since $D_j\le\gamma_{2^j}(G)$. Set
\[
       U=D_{s-1},\qquad N=D_s=U',\qquad K=N\cap Z(U).
\]
Here $N$ is abelian and $K$ is normal in $G$. Write
$\,{}^g z=gzg^{-1}$ and $\Delta_g z=[z,g]=z\,{}^g(z^{-1})$.
On abelian modules $\Delta_g=1-g$ in additive notation.

Take $S_{j+1}$ to consist of the conjugates of all $[a,b]$,
$a,b\in S_j$, by words of length at most $L$ in $S_0$. These symmetric
sets generate $D_{j+1}$. Indeed the normal closure in $G$ is $D_j'$.
For a longer conjugator $g_m\cdots g_1$, expand
$\Delta_{g_m}\cdots\Delta_{g_1}z=1$ for $z=[a,b]$. Exactly one factor
conjugates $z$ or $z^{-1}$ by the full formal word. All others use
strict subwords, so induction gives the assertion.

A list at level $j$ consists of pairs $(g_i,r_i)$ with directions $g_i$
of length at most $q$ in $S_j$ and positive integer orders $r_i$.
An image list applies the iterates $\Delta_{g_i}^{r_i}$ in listed order.
A character list applies them in reverse listed order. For now all
operations are on actual group elements.

Start with $X\in G$ and take $Y_j\in D_j$ arbitrary. For
$j=0,\ldots,s-2$ bracket the current element with $Y_j$ on the right,
then apply a character list $P_j^-$. Bracket with $Y_{s-1}$ to enter
$N$. Apply an image list $P_*$ at level $s-1$ and then image lists
$P_j^+$ at levels $s-2,\ldots,0$. All lists can be empty.

Denote the sums of orders by $t_j^-,t_*,t_j^+$. A nonidentity output
requires
\[
 b=2^s+2^{s-1}t_*+\sum_{j=0}^{s-2}2^j(t_j^++t_j^-)\le L. \tag{D2}
\]
Indeed each difference at level $j$ increases lower central depth by
at least $2^j$. The brackets with the $Y_j$ and the initial depth
account for $1+\sum_{j<s}2^j=2^s$.

\newpage
\heading{Why the maximal lists are admissible}
Among all nonidentity outputs maximize the vector of orders
lexicographically. Read each list in listed order, padded with zeros
to $L$ entries. Compare the lists in the order
\[
       P_*,\ P_{s-2}^+,\ldots,P_0^+,\ P_{s-2}^-,\ldots,P_0^- .
\]
This choice exists by (D2). To see nonemptiness, let $C_j$ be the set
of possible inputs after $j$ brackets with empty lists. Then $C_0=G$ and
$C_{j+1}=\{[x,y]:x\in C_j,\ y\in D_j\}$. By induction $C_j$ is
conjugation invariant and generates $D_j$. Indeed the subgroup
generated by $C_{j+1}$ is normal, and killing it makes the generators
$C_j$ central in the image of $D_j$. In particular $C_s$ generates $N$.

\topic{The image lists}
On $N$ the action of $U$ factors through $U/N$. At each step of $P_*$
the chosen $r$ is maximal with $\Delta_g^r$ nonzero on the current
image for some allowed $g$. If a larger order worked, retain the
prefix, use that order and empty all remaining lists in the comparison.
The resulting nonzero homomorphism on $N$ is detected on $C_s$, a
contradiction. The same argument applies at a zero entry. Thus $P_*N$
is nonzero, is fixed by $U$ and $P_*[N,U]=0$ by commutativity.

Starting at $B=P_*N$, the input to stage $j$ of the plus lists
centralizes $D_{j+1}$. Its span
\[
               M_j=\langle{}^g B:g\in D_j\rangle\le N
\]
still centralizes $D_{j+1}$. The $D_j$-action on it is commutative.
For every prefix $T$ of this list, $TM_j$ is the $D_j$-span of $TB$.
Hence a further power nonzero on $TM_j$ is nonzero on $TB$, and the
same comparison using $C_s$ proves maximality at every step. At the
end $P_j^+B$ is nonzero and fixed by $D_j$. Replace $B$ by this group
and continue. Consequently $P^+=P_0^+\cdots P_{s-2}^+$ takes $P_*N$
into $Z(G)$ with nonzero image.

\newpage
\heading{Simultaneous character selection}
Let $\zeta$ be the scalar character on $Z(G)$, faithful by the
choice of image. The pairing
\[
              F_*(A,B)=\zeta(P^+P_*[A,B]),\qquad A,B\in U,
\]
is nontrivial and alternating on $U/N$. Indeed $P_*$ kills $[N,U]$,
so the commutator is bilinear after this projection, and the
commutators generate $N$. Put $F_{s-1}=F_*$.

\topic{Keep all higher inputs available}
For $j=s-2,\ldots,0$, consider the family of characters
$\lambda_{j+1}(x)=F_{j+1}(x,Y_{j+1})$ on
$D_{j+1}/D_{j+2}$ as all $Y_{j+1},\ldots,Y_{s-1}$ vary.
The action of $D_j$ on this module factors through $D_j/D_{j+1}$.
For a prefix of $P_j^-$ precompose the family by its differences in
listed order, so the first chosen operator is nearest the character.

At each step $r$ is the largest order detected by any current family
member on $\Delta_g^r(D_{j+1}/D_{j+2})$ for any allowed $g$.
A larger detection is nontrivial on some element of $C_{j+1}$,
since these generate. Use its higher $Y$'s, retain the preceding
lists and prefix and set all subsequent entries to zero. This
contradicts maximality. Conversely the actual nonidentity output
witnesses detection at each chosen entry. The argument at a zero
entry makes every terminal character invariant.

The order of the lists matters here. Emptying the later character
lists leaves the first $j+1$ brackets free to realize $C_{j+1}$.
The already selected higher pairings depend only on the indicated
quotients. Thus a change of lift in $D_{j+2}$ cannot affect the
character used for this comparison.

Thus, for all higher arguments,
\[
         F_j(A,B)=\lambda_{j+1}(P_j^-[A,B]),\qquad A,B\in D_j,
\]
is alternating and bilinear on $D_j/D_{j+1}$, since the terminal
character kills $[D_{j+1},D_j]$. This proves the family assertion
by descent. Dependence on each higher $Y_i$ is multiplicative on
$D_i/D_{i+1}$ by the same descent, as every operator is fixed.

The nonidentity output gives $F_0(X,Y_0)\ne1$. By multilinearity we
can choose each $Y_j\in S_j$ for $1\le j<s$ preserving a nonidentity
output. The first pair stays free after this choice.

\newpage
\heading{Shortening the conjugators}
Put $u=L-b$. Fix the preceding nonidentity realization. In the
recursive expressions for every $S_j$ letter in the directions and
the chosen $Y_j$ for $j\ge1$, give each $S_0$ letter of each
conjugating word a Boolean variable. Setting it to zero deletes that
letter. Use the same variable whenever the expression is repeated
or inverted. The resulting word still has admissible directions
and the same lists of orders.

\topic{A filtration of cube functions}
Let $\omega$ be the vector of variables. For $d\ge0$ let $\mathcal C_d$
be the subgroup of group-valued functions under pointwise multiplication
generated by
\[
    \omega\longmapsto g^{\prod_{i\in I}\omega_i},
       \qquad g\in\gamma_{d+|I|}(G),\qquad \gamma_0(G)=G ,
\]
including $I=\varnothing$. The commutator of two generators has support
index $I\cup J$ and value $[g,h]$ there. The lower central inclusion
makes every $\mathcal C_d$ normal in $\mathcal C_0$, and gives
$[\mathcal C_d,\mathcal C_e]\subseteq\mathcal C_{d+e}$.

The switched conjugators lie in $\mathcal C_0$ and constant $S_0$
letters in $\mathcal C_1$. Thus every switched $S_j$ letter lies
in $\mathcal C_{2^j}$ by induction. The depth count (D2) puts the
full output in $\mathcal C_b$.

Let $\mathcal C_{b,t}$ use only generators with $|I|\ge t$.
It is normal in $\mathcal C_b$ by the union identity. Modulo
$\mathcal C_{b,t+1}$ the terms with distinct index sets of size $t$
commute. Hence a member of $\mathcal C_{b,t}$ trivial on every
assignment with exactly $t$ ones belongs to $\mathcal C_{b,t+1}$.
Indeed group the terms of size $t$ by index set, retaining their order
within each set, and evaluate on that set. All larger terms vanish there.

Since $\mathcal C_{b,u+1}=1$, induction from $t=0$ shows that some
assignment with at most $u$ ones gives nonidentity. Fix it. The
orders are still maximal, so all preceding conclusions still hold.
Lengths now satisfy $\ell_0=1$, $\ell_{j+1}\le4\ell_j+2u$.
Every selected generator has length bounded by
\[
                       \ell= 2\cdot4^s(1+u)                 \tag{D3}
\]
in $S_0$. We only shorten the letters used in this realization.

\newpage
\heading{Scalar costs of selected differences}
Use $\tau(\eta)$ for phase distance in turns and
$\Psi(\eta)=\min(1,\tau(\eta)/\epsilon)$ with
$\epsilon=2^{-2R-2}$. Choose $R=R_p\ge q$ large enough that the
mass in (M2) is at most $\theta^r/4$ whenever $r>R$. This follows
from its bounds $O_p(1+r)+O_p(\theta^{r-R})$ with constants independent
of $R$.

Replace each $\Delta_g^r$ by $Q_r(g)$, using $(1-g)^r$ for $r\le R$
and $Q_1$ of (M2) at order $r$ otherwise. By construction
$Q_r(g)\equiv c_r\Delta_g^r\bmod \Delta_g^{r+1}$ with $c_r$ a unit
on every module. The next power annihilates the current image, or
is killed by the current character family, by maximality. Thus the
images stay the same and each character evaluation changes only
by raising to a unit power. This holds inductively across lists
by linearity of the image maps and multiplicativity of the character
pullbacks. Each higher pairing is thus changed by a fixed power
coprime to the group order, independently of its two inputs. Retain the names of all lists and pairings after the change.

If $r<q$ the step must end its list. Indeed, set $e=r+1\le q$ and let
$I$ be the augmentation ideal for the acting abelian group. The powers
$\Delta_g^e$ for allowed $g$ generate $I^e$ as an ideal on the current module. To see
this, polarize over products of at most $e$ generators as in the
metabelian argument. Modulo $I^{e+1}$ their alternating sum gives $e!$
times a product of $e$ generator differences. The integer $e!$ is
invertible, and iteration using nilpotence eliminates the higher
ideal. Thus every product of $e$ differences vanishes
on the image in the first case and is annihilated by every current
character in the second. After the chosen $r$ differences there is
therefore no further detection.

By (M1)--(M2), at a step with admissible input $z$ and character $\phi$,
\[
 \Psi(\phi(Q_r(g)z))\le\sum_{0\le n\le C_pr}
                       a_n\Psi(\phi({}^{g^n}z)),\qquad a_n\ge0. \tag{D4}
\]
The common mass $m_r=\sum_n a_n$ equals $r+1$ for short steps and
is at most $\theta^r/4$ for long ones. Since $r+1\le\theta^r$ for
$r\ge q$, a list of total order $t$ costs at most $C_p\theta^t$.
The resulting words have length $O_p(t)$ in the chosen generators.
For images remove the last step first, pulling any conjugation into
the character. For characters remove the last chosen step first,
retaining the earlier character prefix.

\newpage
\heading{A projection bound for image lists}
Let $H$ be the abelian module of an image list, thus an actual
subgroup normalized by each direction. For a vector $\xi$, and
$k=1$ or $2$, set
\[
 B(z)^2=\sum_{\phi\in\widehat H}\|P_\phi\xi\|^2
                 \Psi(\phi(z))^k,\qquad z\in H ,
\]
where $P_\phi$ are the spectral projections for $H$.
For one step with $z$ in the preceding image, we claim
\[
 B(Q_r(g)z)\le\theta^{kr/2}\big(B(z)+C_p d_\xi(g)\big)            \tag{D5}
\]
up to a factor $C_p$ on the possible terminal step $r<q$.

Raise (D4) to the power $k$, replacing its coefficients by
$m_r^{k-1}a_n$ by convexity. For $r\le R$ use
\[
 B({}^{g^n}z)\le B(z)+n d_\xi(g).
\]
Indeed the left side equals the norm with input $\rho(g^{-n})\xi$
in place of $\xi$ at $z$, and the diagonal operator defining that
norm is a contraction. Since $n\ll_p1$, this proves the short case.

For $r>R$ discard the $\phi$ for which some index $n$ in (D4) satisfies
$\|P_\phi(\rho(g^n)-I)\xi\|>\|P_\phi\xi\|/2$. By orthogonality their
total squared mass is bounded by
\[
      4\sum_{n\le C_pr} d_\xi(g^n)^2\ll_p r^3d_\xi(g)^2 .
\]
Charge this once on the left using $\Psi\le1$. On the remaining
terms bound $\|P_\phi\xi\|^2$ by $4\|P_\phi\rho(g^n)\xi\|^2$.
The character permutation gives
\[
 \sum_{\phi}\|P_\phi \rho(g^n)\xi\|^2
        \Psi(\phi({}^{g^n}z))^k=B(z)^2 .
\]
Thus the retained terms cost at most $4m_r^k B(z)^2$.
Now $4m_r^k\le\theta^{kr}$ and
$r^3\ll_p\theta^{kr}$, proving (D5).

Write $T_i=\sum_{l\le i}r_l$, $T_0=0$ and $t$ for the final sum.
Divide (D5) by $\theta^{kT_i/2}$ at step $i$ and iterate.
Cauchy--Schwarz and $\sum_i\beta_i\ll_p1$ give
\[
 B(Pz)^2\ll_p\theta^{kt}\left(B(z)^2+
         \sum_i\beta_i d_\xi(g_i)^2\right),\qquad
             \beta_i=\theta^{-kT_{i-1}/2}.                    \tag{D6}
\]
The error weights are independent of the vector and the input.

\newpage
\heading{Removing the exterior operators}
Set $J^+=\sum_{j=1}^{s-2}t_j^+$, $J^-=\sum_{j=1}^{s-2}t_j^-$,
$J=J^++J^-$. Empty sums are zero. For $A,B\in U$ let
\[
      z=P_1^+\cdots P_{s-2}^+P_*[A,B]\in M_0 .
\]
Use (D6) on $P_0^+$ with $H=M_0,\ \xi=v,\ k=1$.
Since $P_0^+z$ is central and its directions have displacement
at most $q\delta$, we obtain
\[
 \Psi(F_*(A,B))\ll_p\theta^{t_0^+}
 \left(\delta^2+\sum_{\phi\in\widehat N}
             \|P_\phi v\|^2\Psi(\phi(z))\right).
                                                        \tag{D7}
\]
Here the $N$-character decomposition refines that of $M_0\le N$.

Expand the remaining plus lists by (D4), pulling the conjugations
into the character each time. This gives a nonnegative sum with
mass at most $C_p^s\theta^{J^+}$, common to all characters. Since
$P_*N\subseteq K$ and $K$ is normal in $G$, group the terms by
restriction to $K$. With $u_\chi=P_\chi v$ for the $K$-character
projections, each summand to estimate is
\[
       \sum_{\chi\in\widehat K}\|u_\chi\|^2
                   \Psi(\chi({}^wP_*[A,B])),
                 \qquad d(w)\ll_p J^+\ell\delta.           \tag{D8}
\]
Here $w$ is a product of the words produced by the expansions.
It can lie outside $U$.

\topic{A power chosen on each component}
For a fixed $w$ write $\tau_\chi=\tau(\chi({}^wP_*[A,B]))$.
Omit the zero phases. Choose $a=1$ for $\tau_\chi\ge1/8$ and
$a=\lceil(8\tau_\chi)^{-1/2}\rceil$ otherwise. Then
$1/8\le a^2\tau_\chi\le1/2$. Because $P_*$ kills $[N,U]$,
replacing $A,B$ by $A^a,B^a$ raises the phase value to its $a^2$-th
power. Its cap is therefore one.

\newpage
\heading{The last derived subgroup}
Conjugate the whole list $P_*$ by $w$, using directions
$\,{}^w g_i$ on $N$. The annihilations used for (D6) hold after this
transport. Apply (D6) with $k=2$, $\xi=u_\chi$ and input
$\,{}^w[A^a,B^a]$. At the output every $N$-character over $\chi$ gives
cap one. At the input use $\Psi(\eta)\le\epsilon^{-1}|1-\eta|$.
Subadditivity of displacement on $u_\chi$ gives
\[
 \|u_\chi\|^2\ll_p\theta^{2t_*}\left[
 a^2\big(d_{u_\chi}({}^w A)^2+d_{u_\chi}({}^w B)^2\big)
        +\sum_i\beta_i d_{u_\chi}({}^w g_i)^2\right].
\]
Indeed the input displacement is at most
$2a(d_{u_\chi}({}^w A)+d_{u_\chi}({}^w B))$.

Multiply by $\tau_\chi$ and use $\tau_\chi a^2\le1$.
All the displayed conjugated elements belong to $U$, hence commute
with $K$ and preserve each $\chi$-space. Thus
$\sum_\chi d_{u_\chi}(y)^2=d(y)^2$ for each such $y$.
The $\beta_i$ are common across $\chi$, and the directions satisfy
$d({}^w g_i)\le2d(w)+q\ell\delta$ by (D3).
Since $\Psi\le\tau/\epsilon$, the sum in (D8) is at most
\[
 C_p\theta^{2t_*}
        \big(d(A)^2+d(B)^2+(1+J)^2\ell^2\delta^2\big).
\]
In particular no factor depending polynomially on $t_*$ occurs.

\topic{A bound for the top pairing}
Insert this estimate in (D7), including the exterior mass. Enlarging
$C_p\ge1$ throughout, we get for all $A,B\in U$
\[
 \Psi(F_*(A,B))\le C_p^{s+1}\theta^{t_0^++J^++2t_*}
       \big(d(A)^2+d(B)^2+(1+J)^2\ell^2\delta^2\big).
                                                        \tag{D9}
\]
The two uses of (D6) have different powers. The exterior list at
level zero costs $\theta^{t_0^+}$. The list on $N$ costs
$\theta^{2t_*}$, allowed by (D2) since $s\ge2$.

\newpage
\heading{All inner levels above zero}
We estimate $F_1(A,B)$ for arbitrary $A,B\in D_1$, keeping the
shortened $Y_j$ fixed for $j\ge2$. For $s=2$ this is already
$F_*$. Otherwise start with $X_1=A$ and use $B$ as the second
argument at level one. Expand the character lists in order
$P_1^-,\ldots,P_{s-2}^-$ by (D4). Per term this replaces the first
argument at the next level by
\[
 X_{j+1}={}^{w_j}[X_j,B_j],\qquad B_1=B,\qquad B_j=Y_j\quad(j>1).
\]
The character at the next level is the one used in that selection,
and $d(w_j)\ll_p t_j^-\ell\delta$. Each expression is read on the
appropriate quotient, using the indicated actual representative
at the next bracket. The total mass is at most $C_p^s\theta^{J^-}$.

By $d(X_{j+1})\le2(d(w_j)+d(X_j)+d(B_j))$ the final two
displacements sum to at most
\[
            C_p 2^s(d(A)+d(B)+H\delta),
                 \qquad H=(1+s+J)\ell .
\]
This bound also holds when $s=2$ with no expansion. Thus (D9) gives
\[
 \Psi(F_1(A,B))\le C_p^{s+1}\theta^{t_0^++J+2t_*}
            \big(d(A)^2+d(B)^2+H^2\delta^2\big),           \tag{D10}
\]
with a larger $C_p$.

\topic{The remaining class budget}
Write $r=t_0^-$. Exact accounting gives
\[
 \begin{split}
 L-r-(t_0^++J+2t_*)&=u+2^s+(2^{s-1}-2)t_*\\
   &\quad+\sum_{j=1}^{s-2}(2^j-1)(t_j^++t_j^-)
                \ \ge\ u+2^s+J .
 \end{split}
\]
By (D3), $C_p^{s+1}H^2\ll_p\theta^{u+2^s+J}$.
Indeed the left side is at most an exponential in $s$ times a
fixed polynomial in $u,s,J$, and $\theta>1$ is fixed. This absorbs
every length in (D10) except the conjugator yet to arise at level zero.

\newpage
\heading{Powering the first free pair}
For arbitrary $X,Y\in G$ put $Z=[X,Y]$ and
$D^2=\delta^2+d(X)^2+d(Y)^2$. Expanding $P_0^-$ gives
\[
 \Psi(F_0(X,Y))\le\sum_w c_w\Psi(\eta_w),\qquad
 \eta_w=F_1({}^w Z,Y_1),\qquad
 \sum_w c_w\ll_p\theta^r,\quad d(w)\ll_p r\delta .
\]
The coefficients are nonnegative, and $d(Y_1)\le\ell\delta$.
Put $a=r+1$. The first application of (D10) with the preceding
class budget gives
\[
 \tau(\eta_w)\le\Psi(\eta_w)\ll_p\theta^{L-r}a^2 D^2 .
\]
If $a^2\tau(\eta_w)\ge1/2$ for any term, then
$1\ll_p\theta^{L-r}a^4D^2\ll_p\theta^L D^2$ since
$\sup_{r\ge0}(1+r)^4\theta^{-r}<\infty$.

Otherwise all phases can be multiplied by $a^2$ without wrapping.
By bilinearity,
\[
   a^2\tau(\eta_w)=\tau\big(F_1({}^w(Z^a),Y_1^a)\big).
\]
Now $d({}^w(Z^a))\le2d(w)+a d(Z)\ll_p aD$ and
$d(Y_1^a)\le a\ell\delta$. Apply (D10) again and use the same
class budget. The right side is at most $C_p\theta^{L-r}a^2D^2$.
Cancel $a^2$, use $\Psi\le\tau/\epsilon$ and sum the coefficients.
In both cases we have proved
\[
               \Psi(F_0(X,Y))\ll_p\theta^L D^2 .          \tag{D11}
\]

\topic{Return to the original walk}
The alternating bicharacter $F_0$ is nontrivial. Average (D11) over
the two independent lazy walks of (3)--(4) on the original group.
Since $\Psi(\eta)\gg|1-\eta|$ and $\E D^2\ll E/h$, this yields
$1\ll_p\theta^L E/h$. Rescaling and summing over the irreducible
summands nontrivial on $G''$ proves (D1).
\hfill$\square$
\newpage
\heading{Sharpness outside the metabelian quotient}
The order $\theta^L$ in (D1) is attained even for $p$-groups. More
precisely the supremum of $h_A\|f\|_2^2/E_G(f)$ on nonzero functions
with $P_M f=0$, over these groups and generating laws, is
$\asymp_p\theta^L$ as $L\to\infty$.

\topic{A Heisenberg group with a cyclic action}
Set $R=\mathbb Z[\zeta_p]/p^t$, $\pi=1-\zeta_p$, $n=tq$, $t\ge3$.
Thus $\pi^nR=0$ and $\pi^{n-1}R\ne0$. Let $H=R^3$ have product
\[
  (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy').
\]
Adjoin $r$ of order $p$ acting by $(x,y,z)\mapsto
(\zeta_p x,\zeta_p^{-1}y,z)$. Use the symmetric walk on $r$ and the
two unit axes $X=(1,0,0)$ and $Y=(0,1,0)$. Their conjugates generate
both additive axes, and brackets give the center of $H$.

For $i\ge2$,
\[
 \gamma_i(G)=(\pi^{i-1}R,\pi^{i-1}R,\pi^{i-2}R),\qquad
 G''=(0,0,\pi^2R).
\]
Indeed bracketing the axes with $r$ raises their ideal powers by one,
up to units. Bracketing with the opposite axis supplies the indicated
central power. These operations generate the next subgroup, since
modulo it the previous one commutes with the generators. Taking two
axes in $G'$ gives the formula for $G''$. Thus $L=n+1$ and the
projected walk on $C_p^3$ has $h_A\asymp_p1$.

\topic{A function orthogonal to the quotient}
Use centered power-basis coordinates $u_i$ modulo $p^t$. Put
$m=\lfloor p^{t/2}\rfloor$, $F(u)=\prod_{i=0}^{q-1}(1-|u_i|/m)_+$,
and
\[
             f((x,y,z)r^a)=\exp(2\pi i z_0/p^t)F(x).
\]
Averaging over $G''$ kills this function since $\pi^2R$ contains $p^2$.
Right $r$ leaves it unchanged. Right $X^{\pm1}$ shifts $x$ by
$\pm\zeta_p^a$, with coordinates bounded by one. This costs
$O_p(m^{-2})$ in relative squared norm by the Lipschitz bound, since
the union of supports has size $O_p(m^q)$ in $x$ and
$\sum_x F(x)^2\asymp_p m^q$. Right $Y^{\pm1}$ adds
$\pm x\zeta_p^{-a}$ to $z$, with first coordinate $O_p(m)$ on the
support. This costs $O_p(m^2/p^{2t})$. Thus
$E_G(f)/\|f\|^2\ll_p p^{-t}$. Rounding down the class proves the claim.
\newpage
\heading{The two rates}
For an indicator on $G$ use (D1), (1) and (M14). The abelianization of
$M=G/G''$ is $A$, and its law is the corresponding pushforward. Hence
\[
      h_A/h_G\le h_A/h_M+2C_p\theta^L
                \ll_p\theta^L .
\]
Together with the cyclotomic example this proves the conductance assertion.

\topic{Relaxation times}
On the orthogonal complement of the functions on $M$, (D1) yields
a gap at least $h_A/(C_p\theta^L)$. Since
$\lambda_A\le 2h_A$ and $\theta>1$, the ratio of $\lambda_A$ to this gap is $O_p(\theta^L)$.
On functions on $M$ use the metabelian spectral estimate. Both spaces
reduce the symmetric walk, so the full gap ratio is $O_p(\theta^{2L})$.

Use the cyclotomic example at $L=t(p-1)$ with the walk uniform on the
translation and rotation letters and their inverses, counting repetitions.
Write $x$ for the first translation coordinate modulo $p^t$.
The test function $\exp(2\pi i x/p^t)$ has mean zero and squared norm one.
Right rotations leave $x$ fixed and right translations change it by at
most one, giving energy $O(p^{-2t})$. The projected gap is a positive
constant depending only on $p$. Rounding down the class as before yields
\[
                  S_L^{\ge p}\asymp_p \theta^{2L}.
\]
This completes the proof. In particular for odd-order groups the two
rates are $\sqrt3$ and $3$. Excluding both $2$ and $3$ gives $5^{1/4}$
and $\sqrt5$. Both rates tend to one as $p$ grows, with $p$ fixed
before the class tends to infinity.

\topic{References and scope}
T. Peronvuo, \emph{The Exponential Rate of Cheeger Distortion Under
Abelianization: Weighted Finite Nilpotent Groups and a Reduction to
Metabelian Quotients}, December 2026,
\href{https://hexagonmath.org/pdf/2612.06153v1}{Hexagon 2612.06153v1}.
The two-walk test, quotient comparison and componentwise powering
originate in this work.

U. Hadad, \emph{Kazhdan constants of group extensions},
Internat.\ J.\ Algebra Comput.\ 20 (2010), no.\ 5, 671--688,
\href{https://arxiv.org/abs/0902.3152}{arXiv:0902.3152}.

J. Hermon, X. Huang and J. Salez, \emph{Cutoff for random walks on
nilpotent groups}, October 2026,
\href{https://arxiv.org/abs/2610.35561}{arXiv:2610.35561v1}.

The proof above is completely self-contained and removes all
class-dependent polynomial losses from both the metabelian and
non-metabelian conductance comparisons via (M3)--(M13) and (D2)--(D11).
The companion repository supplies an exact integer Python verification
suite and a Lean~4 formalization blueprint. Optimal prime-dependent
multiplicative constants remain open.
\end{document}